\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,calc,xcolor,hyperref}

\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={Clique deletion and the torsion class of Artin group homology}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} Clique deletion and the torsion class\\[3pt]of Artin group homology\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
For an epimorphism from a right-angled Artin group onto a free abelian group of positive rank, we describe homology over the crossed product with the Hughes-free division ring of the kernel. Compatible classes on induced deletions recover the module. In the torsion Grothendieck group, only singleton terms remain. Their multiplicities are dimensions of kernels of inclusion maps, which gives a correction to the link formula without a vanishing assumption in the next degree.
\end{abstract}
\section*{1.\enspace A deletion formula at the level of modules}\label{a-deletion-formula-at-the-level-of-modules}

Let \(L\) be a nonempty finite flag complex on \(V\), \(G=A_L\) the right-angled Artin group with generators \(g_v\), and \(\chi:G\to\Lambda\cong\mathbb{Z}^a\) an epimorphism, \(a\ge1\). Write \(x_v=\chi(g_v)\), \(K=\ker\chi\) and \(U=[G,G]\). Use a commutative field \(F\), the Hughes-free division ring \(D_K\) of \(FK\) and the crossed product \(S=D_K*\Lambda\) formed with the group lifts. We take homology with the right \(G\)-action on \(S\) by multiplication. The remaining module structure on \(N_k=H_k(G;S)\) is on the left. The Ore field of \(S\) identifies with the Hughes-free field for \(G\).

A clique \(B\) includes the possibility \(\varnothing\). It is independent when the \(x_v\), \(v\in B\), are rationally linearly independent. Write \(\mathcal{I}\) for the independent cliques. Use

\[
\begin{split}
 M_B&=S\big/\sum_{v\in B}S(g_v-1),\\
 H_B&=\widetilde H_{k-1}(L-B;F),\qquad
 W_B=\ker\left(M_B\longrightarrow\bigoplus_{C\supsetneq B}M_C\right).
 \end{split}                                                     \tag{1}
\]

Here \(L-B\) is induced deletion. The reduced group in degree \(-1\) is \(F\) for the complex consisting of the empty face alone. For \(B\subseteq C\), use the quotient \(\pi_{BC}:M_B\to M_C\) and the inclusion-induced map \(i_{CB}:H_C\to H_B\). They go in opposite directions. A dependent clique gives \(M_B=0\), since the ideal contains a nonidentity difference \(k'-1\) from the kernel group, a unit of \(D_K\). Put \(M_B=0\) on noncliques too.

\par\medskip\noindent\textbf{Theorem 1.} There is a natural \(S\)-linear isomorphism from \(N_k\) onto the following space of families:

\[
\boxed{\quad
 \begin{gathered}
 z_B\in M_B\otimes_F H_B\quad(B\in\mathcal{I}),\\
 (\pi_{BC}\otimes1)z_B=(1\otimes i_{CB})z_C
                  \qquad(B\subseteq C,\ B,C\in\mathcal{I}).
 \end{gathered}\quad}                                           \tag{2}
\]

Only inclusions adding one vertex are needed. The rank over the Ore field is \(\dim_F H_\varnothing\). The actual torsion submodule consists exactly of families with \(z_\varnothing=0\).

Write \(\mathcal T_S\) for the category of finitely generated left \(S\)-modules killed by passage to the Ore field. For \(v\in V\) define

\[
d_v=\dim_F\ker\left(
            \widetilde H_{k-1}(L-v;F)
                 \longrightarrow\widetilde H_{k-1}(L;F)\right).
                                                                  \tag{3}
\]

\par\medskip\noindent\textbf{Theorem 2.} For all \(k\ge0\), with no rank hypothesis,

\[
[\mathrm{tor}_S N_k]
       =\sum_{x_v\ne0}d_v[\,S/S(g_v-1)\,]
                \quad\text{in }K_0(\mathcal T_S).               \tag{4}
\]

Consequently the Newton polytope of this torsion submodule, modulo lattice translation, is \(\sum_v d_v[0,x_v]\). The assertion is at class level. The higher terms in (2) can be nonzero even when (4) vanishes.

In the full abelianization \(\Lambda=\mathbb{Z}^V\) write \(e_v\) for the coordinate vectors. With \(F=\mathbb{Q}\), the rank of \(N_k\) is the ordinary \(\ell^2\)-Betti number \(b_k^{(2)}(G)\) by the Linnell identification for right-angled Artin groups. Thus if \(b_k^{(2)}(G)=0\) the homology polytope of {[}O{]} is

\[
P_k=\sum_{v\in V}\widetilde b_{k-1}(L-v;\mathbb{Q})
                                          [0,e_v] .             \tag{5}
\]

Equation (5) concerns {[}O, Problem 1.6{]} in the cited version. That question concerns the unsymmetrized class. A formula for widths of intervals in rank-one quotients would by itself leave a gap.

The long exact sequence at \(v\) gives in every degree

\[
d_v=\widetilde b_{k-1}(\mathrm{lk}_L v;F)
       -\mathrm{rank}\!\left(\widetilde H_k(L;F)
             \to\widetilde H_{k-1}(\mathrm{lk}_L v;F)\right).
                                                                  \tag{6}
\]

The second term is the rank of the map retaining the terms through \(v\) and removing that vertex with the boundary signs. In particular (5) recovers the link formula of {[}O, Theorem 1.5{]} under the extra vanishing \(\widetilde H_k(L;F)=0\). For a four-cycle all four residue maps at \(k=1\) are onto. Olmez already pointed out the resulting failure of the endpoint assertion of {[}FHL, Theorem 3.12(2){]} in {[}O, Remark 1.3 and Example 7.11{]}. We use that example as a check and claim no priority for it.

\section*{2.\enspace Simultaneous interpolation}\label{simultaneous-interpolation}

First take the full abelianization \(H=\mathbb{Z}^V\), \(K=U\), \(S=D_U*H\). We use the universal property of the Hughes-free field for \(FU\) from {[}JZ, Theorem 1.1 and Corollary 1.3{]}. The group \(U\) is residually torsion-free nilpotent as a subgroup of a right-angled Artin group. In particular every finite matrix over \(FU\) has rank over \(D_U\) at least its rank under a homomorphism to a field.

The finite-box strategy also appears in an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/a6778b69da1f477ab410123d702851d3b148f510/18-A-Deletion-Formula-for-Coabelian-Subgroups.pdf}{earlier kernel calculation}. Here we retain the maps of the entire clique diagram. We prove the following lifting statement. Given a list \(T_1,\ldots,T_l\) of cliques, any tuple \(m_i\in M_{T_i}\) with the same images for each pair in \(M_{T_i\cup T_j}\) lifts from a single element of \(S\). No condition is imposed for a nonclique union. In other words, the following complex is exact in the middle:

\[
M_\varnothing\xrightarrow{d_0}\bigoplus_i M_{T_i}
       \xrightarrow{d_1}\bigoplus_{i<j} M_{T_i\cup T_j},
 \qquad d_1(m)_{ij}=\pi_{T_i,T_i\cup T_j}m_i-
                         \pi_{T_j,T_i\cup T_j}m_j .
 \tag{7}
\]

For a nonclique the sum of the corresponding left ideals is indeed all of \(S\): it contains a commutator minus one from a nonadjacent pair. That commutator is nontrivial by retraction to the free group on the pair, hence its difference from one is a unit of \(D_U\). Pairwise comaximality of left ideals alone would not prove (7).

\subsection*{2.1.\enspace Finite boxes}\label{finite-boxes}

Set \(A_T=\langle g_v:v\in T\rangle\). There is an identification of left \(D_U\)-spaces

\[
M_T=D_U\otimes_{FU} F[G/A_T].
 \tag{8}
\]

Indeed \(S=D_U\otimes_{FU}FG\) as a right \(FG\)-module with left \(D_U\) action, and the quotient by the listed differences imposes right \(A_T\) coinvariants. The \(U\) action on \(G/A_T\) is free since abelianization is injective on the clique subgroup. Its orbits are indexed by \(H/\mathbb{Z}^T\).

In \(S\) use the lifts of the box \([-q,q]^V\cap H\) as a \(D_U\) basis of a finite subspace, and use its images \(M_T(q)\) in each target. These images have dimension \((2q+1)^{|V|-|T|}\) with one basis element for each complementary coordinate tuple. Each projection in these bases has entries in \(FU\): a chosen representative maps to a unique \(U\)-translate of a chosen representative in the next orbit. For a representation of \(U\) on rows \(E^{1\times b}\) over a field extension \(E/F\), replacing \(D_U\) in (8) by those rows thus multiplies every dimension by \(b\) and applies the representation to the finite matrices. It suffices to obtain (7) in these boxes for all sufficiently large \(q\), because finite supports exhaust all terms and the box spaces are actual subspaces.

\subsection*{2.2.\enspace A scalar test on the commutator subgroup}\label{a-scalar-test-on-the-commutator-subgroup}

Take \(E\) algebraically closed over \(F\). For every nonedge \(e\) choose a distinct prime \(l_e\ne\mathrm{char}F\) and a primitive \(l_e\)-th root \(\zeta_e\). On \(\mathcal{H}=\bigotimes_e E^{l_e}\) use the following matrices. Choose an ordering of the ends of each nonedge. The first end acts on its factor by \(D e_j=\zeta_e^j e_j\), the second by \(C e_j=e_{j+1}\), with indices modulo \(l_e\); all other generators act trivially there. These are the diagonal and shift matrices of the finite Heisenberg representation, satisfying \(DC=\zeta_e CD\). Denote the tensor action of \(g_v\) by \(A_v\). Adjacent generators commute, so the construction defines \(\rho:G\to GL(\mathcal{H})\). With no nonedges use the one-dimensional trivial representation.

The image modulo scalar matrices is abelian. Hence \(\rho(u)=\psi(u) I_b\) on \(U\), where \(b=\dim_E\mathcal{H}\) and \(\psi:U\to E^\times\) is a character. This is the special advantage of the \textbf{full} abelianization. By \href{https://doi.org/10.1007/s00029-021-00691-w}{Jaikin-Zapirain, Theorem 1.1 and Corollary 1.3}, \(D_U\) exists and is universal: \(U\) is residually torsion-free nilpotent as a subgroup of a right-angled Artin group. For every finite matrix \(P\) over \(FU\),

\[
\mathrm{rank}_E\rho(P)
           = b\,\mathrm{rank}_E\psi(P)
           \le b\,\mathrm{rank}_{D_U}P .
 \tag{9}
\]

The inequality uses an ordinary homomorphism into a field. No universality assertion for homomorphisms to a matrix algebra is required.

More explicitly, \(\psi\) extends linearly to a ring homomorphism \(FU\to E\). One can replace \(E\) by the subfield generated by its image without changing any matrix rank. Reordering row and column coordinates then gives \(b\) copies of the specialized matrix. The comparison is applied before passing from \(U\) to \(K\).

\subsection*{2.3.\enspace Coordinate form of the test}\label{coordinate-form-of-the-test}

Use rows for the right action. The test space at \(\varnothing\) is \(E[H]^{1\times b}\) by \(u\otimes g\mapsto u\rho(g)t^{\bar g}\), where \(\bar g\) denotes abelianization. Imposing the relation at \(v\) amounts to taking the quotient by rows multiplied on the right by \(t_v A_v-I\). Inside the box, put \(P_v(q)=\mathrm{span}_E(t_v^j:-q\le j\le q)\) and \(P(q)=\bigotimes_v P_v(q)\).

For a clique \(T\), its quotient on the whole Laurent space decomposes by simultaneous eigenspaces of its commuting diagonalizable matrices. Explicitly one evaluates \(t_v=\lambda_v^{-1}\) for \(v\in T\) and restricts the row to the joint \textbf{column} eigenspace \(\bigcap_{v\in T}\ker(A_v-\lambda_v I)\). The direct sum over joint eigenvalues gives exactly the quotient. To see it, diagonalize the clique matrices together and take the ordinary quotient by \((t_v\lambda_v-1:v\in T)\) separately at every column. This description also identifies the kernel on the box by restriction.

Take \(2q+1\) at least the maximum number of distinct eigenvalues of any \(A_v\). For each \(v\), evaluations on all its inverse eigenvalues are independent on \(P_v(q)\) by Laurent interpolation: multiply by \(t_v^q\) to use ordinary polynomials at distinct nonzero points. Choose a basis consisting of one interpolation polynomial per point with values \(1\) there and \(0\) at the others, completed by a basis of the common kernel. Take the tensor basis of \(P(q)\). A basis monomial in these new factors assigns either one eigenvalue or the kernel symbol at each \(v\). Distinct tensor terms which survive evaluation in \(T\) are distinguished by the joint eigenvalue tuple on \(T\) and the remaining basis indices. Hence at every clique the test quotient is the direct sum of the individual tensor-term quotients, with zero component if a kernel symbol occurs in \(T\).

Fix such a tensor term. A specified eigenvalue of \(A_v\) determines one eigenline on each incident nonedge factor and leaves all other factors unrestricted. Indeed all local eigenvalues are roots of unity of pairwise coprime orders, so their product determines each one. On a given nonedge at most two lines have been specified, one at each end. They are distinct: a shift eigenvector has all coordinates nonzero whereas a diagonal eigenvector occupies one coordinate. Choose a basis containing the specified lines on each factor. In the resulting tensor basis every prescribed column eigenspace is coordinate, and opposite ends of a nonedge have disjoint coordinate sets. For a dual row coordinate let \(B\) be the set of vertices allowing that coordinate. It is a clique. The coordinate survives at \(T\) exactly for \(T\subseteq B\), and the surviving projection maps are identities, by using representatives of this one fixed row coordinate at all cliques.

For this coordinate (7) just says that a tuple of scalars on the indices \(i\) with \(T_i\subseteq B\) lifts from one scalar if all pairs agree. This proves test exactness.

The basis of each nonedge factor may depend on the fixed tensor term. This causes no compatibility problem. The Laurent evaluation basis first splits the diagram into summands indexed by those terms. Every further evaluation kills a summand or preserves its index, since the unevaluated coordinates keep their basis indices while the evaluated ones keep their eigenvalue labels. Within one summand the same choice of column bases works at all cliques. No simultaneous diagonalization of nonadjacent generators is being used.
 By (9), the sum of the two original ranks is at least the test rank sum divided by \(b\), hence at least the original middle dimension. Since the maps compose to zero, equality holds. This proves (7).

The lower bound on the box size cannot simply be omitted. For a single nonedge, take the two singleton quotients and the box consisting only of degree zero. In the test the two restriction maps are isomorphisms on this box, while the common target is zero. The diagonal map to two copies of the row space is not onto. This small box does not compute the directed union.

\section*{3.\enspace Localization and a diagram splitting}\label{localization-and-a-diagram-splitting}

For a general quotient let \(H_0=\ker(H\to\Lambda)\). Inside the Hughes-free division ring of \(G\) one has

\[
R=D_U*H_0,\qquad D_K=\mathrm{Ore}(R),\qquad
            S\cong D_K\otimes_R (D_U*H)
.
                                                                 \tag{10}
\]

The last isomorphism is one of right \(D_U*H\)-modules. Use a basis of \(H\) adapted to \(H_0\) and adjoin the successive lifts. In a cyclic quotient the powers of a lift are independent over the division closure of the previous group by Hughes freeness. For groups not finitely generated a putative dependence would already use finitely many group elements in the earlier group and a single lift, so the finitely generated definition suffices. Nonzero elements can be inverted inside the ambient field, hence the Ore division field of each successive skew Laurent extension equals the corresponding division closure. Grouping by cosets of \(H_0\) now gives (10), and the same argument gives the Ore field of \(S\). This uses the restriction of the Hughes-free field to subgroups, with the division closure of their group algebras.

Thus \(S\) is flat on the right over the full crossed product. In particular the middle exactness just proved passes unchanged to the clique diagram for \(\chi\), including its zero terms. We have avoided specializing a matrix ring on the larger kernel \(K\). Write \(D=D_K\) from now on.

Filter the coefficient diagram by

\[
\mathcal F_j M_T=
 \ker\left(M_T\longrightarrow
             \bigoplus_{\substack{B\supseteq T\\|B|>j}}M_B\right).
 \tag{11}
\]

This starts at zero for \(j=-1\), since the direct sum then includes the identity. The inclusions and projections are \(S\)-linear. Projection onto the \(j\)-cliques containing \(T\) induces an isomorphism

\[
\mathrm{gr}_j M_T \longrightarrow
             \bigoplus_{\substack{B\supseteq T\\|B|=j}} W_B .
 \tag{12}
\]

The kernel before passage to the graded piece is exactly \(\mathcal F_{j-1}M_T\). For surjectivity prescribe those entries, zero at all other \(j\)-cliques, and zero on every larger clique. Any two different \(j\)-cliques have union of size greater than \(j\). Compatibility is exactly the vanishing defining \(W_B\). Apply (7) to lift the whole list to \(S\), then project to \(M_T\). The maps between the right sides of (12) forget summands.

We need degeneration on homology, not just (12) on chains. For each \(B\) one can choose a \(D\)-linear lift \(\ell_B:W_B\to S\) with the above prescriptions and zero at \textbf{all cliques not contained in \(B\)}. To check the extra condition, include \(B\) and all cliques not contained in \(B\) in the list, with zero prescribed on the latter. Their unions with \(B\) either fail to be cliques or strictly contain \(B\). Use (7) and choose a linear section over the division ring. Projecting each \(\ell_B\) now gives a morphism of \(D\)-diagrams from the constant \(W_B\) on faces of \(B\), zero elsewhere, to the original diagram. Their sum is a filtered isomorphism, since it is an isomorphism on (12). This strengthening of the lifting prescription is needed: zero at the other cliques of the same or greater size alone would not ensure a morphism of diagrams.

\section*{4.\enspace The homology map and the compatibility equations}\label{the-homology-map-and-the-compatibility-equations}

Let \(\mathcal{P}\) be the face poset including \(\varnothing\). Take the flag chain complex with a copy of \(M_{\sigma_0}\) on each chain \(\sigma_0<\cdots<\sigma_i\). The differential projects the first coefficient when dropping the least face and otherwise uses the identity, with alternating signs. This computes \(N_i\) as in {[}O, Proposition 7.6{]}. For completeness, resolve the universal Salvetti chain complex horizontally by flags of cliques and vertically by chains of the full preimage of the coordinate torus at the least face. For a lifted cell of type \(T\), the horizontal augmented complex is that of the poset of faces containing \(T\), with equivariant contraction obtained by adjoining \(T\). Thus exactness survives tensoring over \(FG\) with the coefficient ring. In the full abelianization case the vertical homology at \(T\) is \(H_j(A_T;S)\) for \(A_T=\langle g_v:v\in T\rangle\). It is \(M_T\) in degree zero and zero above, since \(S\) is free on the right over \(F A_T\) by sorting degrees modulo \(\mathbb{Z}^T\) and choosing an \(F\)-basis of \(D_U\). For the general quotient apply flat localization as in (10). All these constructions keep the left module structure.

For a fixed \(B\in\mathcal{I}\), project coefficients from \(M_{\sigma_0}\) to \(M_B\) on flags whose least face is a subset of \(B\), and to zero otherwise. This gives a chain map to the relative flag complex with constant coefficients \(M_B\) for the pair

\[
(\mathcal{P},\mathcal{P}'_B),\qquad
           \mathcal{P}'_B=\{T\in\mathcal{P}:T\not\subseteq B\},
                                                                 \tag{13}
\]

where the notation denotes order complexes. The first is a cone and the second retracts up to homotopy to the nonempty face poset of \(L-B\) by \(T\mapsto T\setminus B\). This order-preserving map is bounded above by the identity. The relative homology in degree \(k\) is \(H_B\), naturally also when the second poset is empty. Naturality for \(B\subseteq C\) follows by including the smaller retracted poset for \(L-C\) directly in that for \(L-B\). The chain projections therefore yield precisely the equations in (2).

In detail, for \(B\subseteq C\) one has \(\mathcal P'_C\subseteq\mathcal P'_B\). The quotient on the relative chain complexes goes from the \(C\)-pair to the \(B\)-pair. It kills precisely the additional flags whose least face is contained in \(C\) but not in \(B\). On all surviving flags the two coefficient paths agree by transitivity of the quotient maps. This explains the opposite directions of the two maps in (2).

To see that the map onto families is an isomorphism, restrict to \(D\) and use the simultaneous splitting of Section 3. The copy indexed by \(C\) in the chain complex has homology \(W_C\otimes_F H_C\). On the right of (2) it can occur only in entries \(B\subseteq C\). Those entries are uniquely determined by the entry at \(C\), by applying \(1\otimes i_{CB}\), and every such choice is consistent. At \(C\) the projected chain map on this summand is the identity with the corresponding relative coefficients. This proves bijectivity. The original map was \(S\)-linear, so its inverse is \(S\)-linear, without choosing an \(S\)-linear splitting.

The kernel of the entry at \(\varnothing\) is torsion: it embeds into the sum over nonempty cliques, whose modules all become zero over the Ore field. The target of that entry is free. On extending (2) to the Ore field there is only one entry and no remaining constraints. This proves the rank and torsion assertions of Theorem 1.

\section*{5.\enspace The class of the actual torsion submodule}\label{the-class-of-the-actual-torsion-submodule}

Choose a primitive integer character on \(\Lambda\) nonzero on every nonzero \(x_v\), and take \(R\) to be the crossed product of \(D\) with its kernel. For each nonempty independent \(B\), \(M_B\) is finite over \(R\). Indeed, using powers of one \(g_v\) with \(v\in B\), every representative degree may be moved on the right into a fixed finite set of character levels without changing its coset. Each level is cyclic over \(R\) before passage to the quotient. If \(|B|\ge2\), a nonidentity element of \(A_B\) has height zero and its difference from one is a nonzero element of \(R\) annihilating the generator. More explicitly choose such an element with nonzero abelian degree, possible by independence. Its difference conjugated by each of the finitely many homogeneous lifts annihilates the corresponding \(R\)-generator. Thus \(M_B\) is \(R\)-torsion.

Here \(R\) is a crossed product of a division ring by a finite-rank free abelian group. It is left Noetherian and Ore by writing it as successive skew Laurent extensions. In particular the finiteness needed in the cancellation lemma passes to submodules as well as quotients.
 All subquotients of finite sums of these higher modules are \(R\)-finite and \(R\)-torsion. Their classes in \(K_0(\mathcal T_S)\) vanish by {[}O, Lemma 7.10{]}. With \(S=R[t^{\pm1};\alpha]\), the cancellation is the exact sequence

\[
0\longrightarrow S\otimes_R Y\xrightarrow{\theta-1}
          S\otimes_R Y\longrightarrow Y\longrightarrow0,\quad
          \theta(s\otimes y)=st\otimes t^{-1}y .
                                                                 \tag{14}
\]

The two induced terms belong to \(\mathcal T_S\) and in Laurent degrees \(\theta\) is a bilateral shift.

In (2), project a torsion family to all singleton entries. Since \(z_\varnothing=0\), the target may be restricted to \(\bigoplus_{v:x_v\ne0} M_v\otimes_F\ker i_{\{v\},\varnothing}\), writing \(M_v=M_{\{v\}}\). The image contains the sum with each \(M_v\) replaced by \(W_{\{v\}}\), simply by using a single nonzero entry and zero in all other positions. The difference between these two sums is a subquotient of sums of higher modules, as is the kernel of projection. Their classes vanish by (14). This proves (4). The Newton statement follows because a single relation \(g_v-1\) gives the segment with endpoints \(0,x_v\). In particular no commutativity of the underlying division coefficients has been assumed.

\section*{Verification and provenance}
\begingroup\small
Lean checks the rank comparison given a test complex, the lift of a single coordinate and the endpoint arithmetic in (6). Python checks the deletion and residue dimensions for small flag complexes in degree one over two fields. The separate script \texttt{anc/ranks.py} uses NumPy to check (7) over the field of seven elements in raw row coordinates, with a degree-zero negative control. These checks do not construct the Hughes-free field, prove the simultaneous diagonal argument or establish (2) over the crossed product.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/78ab87910082445a53561f04e1994b3eb7c31522/21-Clique-Deletion-and-Torsion-for-Right-Angled-Artin-Groups.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. Some auxiliary proofs were adapted from a Gemini-assisted Lean development. No external peer review is claimed.\par\endgroup

\end{document}